\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{enumitem,microtype}
\usepackage[hmargin=1.04in,vmargin=0.98in,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{163E58}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Thermal degeneracy and logarithmic correlations in the critical random-cluster model},pdfauthor={Yan Ru Pei},pdfkeywords={conformal field theory, critical phenomena, random-cluster model}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}

\newcommand{\ve}{\varepsilon}
\newcommand{\bL}{\overline L}
\newcommand{\ip}[1]{\left\langle #1\right\rangle}

\newcommand{\ii}{\mathrm i}

\newcommand{\cA}{\mathcal A}

\title{\bfseries Thermal degeneracy and logarithmic correlations\\in the critical random-cluster model}
\author{Yan Ru Pei\\[2pt]\small\texttt{yanrpei@gmail.com}}
\date{December 24, 2026. Version 4\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25604592}}
\begin{document}
\maketitle
\begin{abstract}
We compute the thermal coefficient of the covariance of two
connections in the critical planar random-cluster model with cluster
weight \(1<q<4\). The coefficient is a ratio of gamma
functions and equals \(1/4\) at the Ising point. We also show that for
every \(r\ge2\) the level-two null equation of the thermal field forces a
logarithm in the probability of an exact partition of \(2r+4\) sites. The
earlier versions of this paper assumed several properties of the plane
model. Here they are replaced by theorems from later preprints of the
author, and the lowest order for \(r\) clusters that cross an
annulus is proved from the exponents of alternating arms and the
separation of arms. The preprints used here are not yet refereed. The
preprints of the author rest on a preprint of OpenAI on the loops in the
whole plane, which is not refereed either, and a public audit disputes its
proof.
\end{abstract}

\section{A coefficient of two connections}

Write \(P_{12}\) for the scaling density of a connection between
\(z_1,z_2\) in critical square-lattice FK percolation in the plane.
The normalization is \(P_{12}=|z_1-z_2|^{-2d}\).
Write \(P_{12,34}\) for the joint density that both pairs connect.
The pairs may belong to the same cluster. Thus
\(P_{12,34}=P_{1234}+P_{12|34}\), where bars separate distinct
clusters. This distinction matters even at the leading orders of
a collision. The densities are those of \cite[Proposition~2.1]{Geo}. Set
\[
 t=\frac{\pi}{\arccos(-\sqrt q/2)},\quad
 d=\frac{(2-t)(3t-2)}{8t},\quad
 H=\frac{3t}{2}-1,\quad h=\frac H2,\quad
 A_k=\frac{k^2-(t-1)^2}{2t}.
\]
Here \(1<t<3/2\). Put \(z_{ij}=z_i-z_j\) and
\(w=z_{12}z_{34}/(z_{13}z_{24})\). Our first observable is
\[
       C(w)=\frac{P_{12,34}}{P_{12}P_{34}}-1 .
\]
Our second observable specifies the entire partition. Put \(r\)
points in each of two discs and join them in \(r\) distinct
clusters across the discs. In each disc add two points forming
a separate cluster confined to that side in the list of marks.
The actual paths of a cluster can leave the disc.

\begin{theorem}[Given the inputs of Section~\ref{sec:status}]\label{main}
Let \(1<q<4\).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item The limit
\[
             K=\lim_{w\to0}|w|^{-H} C(w)
               =\frac{v_2}{u(uv_2-u_2v)}
\]
exists and is positive. The four numbers on the right are given in
\eqref{matrix}. For \(q=2\), \(K=1/4\).
\item Let \(r\ge2\), and take the partition of \(2r+4\) points described
above. There is a smooth compactly supported test of the \(2r+4\) points for
which the expansion in the ratio \(e^{-T}\) of the radii
of the two discs has nonzero coefficients at the order
\(A_r+t/2\) in both spins \(\pm r\), and a nonzero coefficient of
\(T\exp[-(A_r+t/2+r)T]\) at spin zero. The test can be chosen as a product of a
test of the \(r+2\) points in one disc and a test of the \(r+2\) points in the
other.
\end{enumerate}
\end{theorem}

In (ii) the \(r+2\) points of the inner group are multiplied by
\(e^{-T+\ii\theta}\), the density by \(e^{-(r+2)dT}\), and the spin is the
Fourier index in \(\theta\). See Section~\ref{setup}. The theorem says
nothing about the logarithms of other orders, and it does not exclude
higher powers of \(T\) for other tests.

The thermal exchange and cancellation in the inclusive sum have
a history in Potts theory \cite{PRS,VJ}. The null-vector method
and the hypergeometric connection calculation are classical
\cite{BPZ,D}. Logarithmic representations for the Potts and loop
models are discussed in \cite{N,L}. The orders in (ii) are those of a
representation with a Jordan block of rank two that is conjectured
in~\cite[(4.4)]{N}, where it is called \(\mathcal W^-_{(r,1)}\). For \(r=2\) there is
numerical evidence for this block in~\cite[Section~4.2]{L}. For critical site
percolation on the triangular lattice Camia and Feng~\cite[Theorem~1.1]{CF} prove a
logarithm in a sum of connection probabilities of four points. For \(q=4\) Chen, Xia and
Zhou~\cite{CXZ} compute the connection probabilities of four points in the
plane. By Corollary~1.2 and formula~(1.3) there, \(C(w)=\frac12|w|^{1/2}(1+o(1))\). This agrees with
the limit of part (i) as \(q\) increases to \(4\), where \(H\) and \(K\) both tend to
\(\frac12\). Our aim is to determine what
these calculations force in specified geometric probabilities.

\subsection{What the results rest on}\label{sec:status}

Theorem~\ref{main} is derived from theorems of recent preprints that have
not been refereed. We take these theorems as given.

\paragraph{Two preprints of the author.}
Part (i) is essentially contained in~\cite[Propositions~9.1 and~18.1]{Geo}. The
limit and \(K>0\) are in the proof of the first of these propositions, and the
second one is the formula for \(K\). We keep part (i) here, because the earlier
versions of this paper stated it under assumptions and because the proof of part (ii)
uses the same equation.

The densities, their expansions, the correlations of projected fields, the
value \(K>0\) as a normalization and the two level-two equations are taken
from~\cite{Geo}. Section~\ref{setup} lists the statements with their places.
The probabilities of \(2r\) alternating arms are taken
from~\cite[Theorem~1]{Arms}. They are used in Section~\ref{sec:ground} and
only for part (ii). Both preprints rest on the convergence of the loops of the
critical model in the whole plane to a nested conformal loop ensemble,
Theorem~1.1(ii) of a preprint of OpenAI~\cite{OAI}, and on theorems of a
preprint of Ambrosio, Miller and Yuan~\cite{AMY}. The first one also uses the
exploration of a square in Sections~13--15 of~\cite{OAI}, facts on pure partition functions from a preprint of Feng, Liu,
Peltola and Wu~\cite{FLPW} and, for \(K\), the thermal field, the Virasoro action on the states and
their correlations, the mixing rate of~\cite[Theorem~1.1, (3)]{M}, a further
preprint of the author. So both parts of the theorem depend on this rate. That
paper quotes the convergence of the loops from a later preprint of
OpenAI~\cite{OAI2}. More on these inputs is in Section~1.1 of~\cite{Geo} and
Section~1.3 of~\cite{Arms}. AI tools checked for us the statements of~\cite{AMY}
that are used and found points that need repairs, none of which in our view
affects them. This check does not replace peer review.

\paragraph{Separation of arms.}
Section~\ref{sec:ground} uses Theorem~8 of a preprint of Gassmann, Manolescu
and Mohanarangan~\cite{GMM}, for alternating arms only. AI tools checked the
proof of this theorem in this case, with small repairs that do not change
the theorem. This check does not replace peer review.

\paragraph{The loops in the plane.}
A public audit~\cite{Jardine}, carried out with AI agents, concludes
that the main theorem of~\cite{OAI} is not established by the proof as
written. It rates this finding critical, and reports that three further AI
checks tried to refute it and did not. The objection concerns the power
saving in (9.7) of~\cite{OAI} (Section~9.3 there, Section~7.3 in the
numbering of the audit), which is used to estimate mixed second differences
of a certain function. According to the audit, its derivation never uses
the differences. The same argument would then also bound the function
itself, which contradicts other statements of~\cite{OAI}. AI readers examined
this objection for us. The first two agreed with the audit. The later ones
did not, and neither do we.
The function contains two insertions, each of which is a sum over the
position of a marked step on a lattice path. After taking differences only
finitely many positions remain, and an insertion then costs only a
constant. For the function itself the number of positions is of the order
of the inverse mesh size, and in the copies which are reflected an odd
number of times the text gives no bound for this sum. So the argument, as
written, does not give a power saving for the function itself. The estimate~(9.7) is
derived in our note~\cite[Sections~3--5]{Saving} from other statements
of~\cite{OAI}, which the note does not prove, and Section~6 of the note answers
the objection. The points in the proof of Theorem~1.1(ii) of~\cite{OAI} for
which we found that a repair is needed are listed in Section~8 of the note. The
list need not be complete. See
also~\cite[Section~1.1]{Jordan}. The estimate is disputed, and all results of the present paper depend on it.
The proof in~\cite{OAI2} for \(q<4\) follows~\cite{OAI}, and its Section~9.3
contains the same estimate (9.7), so it is no independent support. The audit
reports no gap in this later manuscript, but notes that it could not
check the argument of Section~9 line by line. That the objection applies
there too is our own conclusion. AI tools also
checked the whole proof of Theorem~1.1(ii) in~\cite{OAI}, taking the published
results used there for granted. They found several points that need repairs,
none of which, in our view, affects the statement. These checks were
made by AI tools only, and they do not replace peer review.

\paragraph{Changes since version 3.}
Versions~1 to~3 proved Theorem~\ref{main} under assumptions on the plane
model, which were listed in Section~2 there. These assumptions are gone.
Section~\ref{setup} now quotes theorems of~\cite{Geo}, and
Section~\ref{sec:ground}, which is new, proves the one property that is not
stated there. Section~\ref{normalized} is a shorter form of the earlier
calculation of \(K\). Section~\ref{sec:log} gives the proof of part (ii)
in full. The value \(q=3\) no longer needs a separate argument, because the
results of~\cite{Geo} that we use hold there as well. The formula for \(K\)
and the orders in part (ii) are the same as before.

\begin{remark}[The earlier implication]
The argument of versions~1 to~3 is an implication that does not use the
results of~\cite{Geo} on the thermal field. Suppose that the plane densities have
the properties listed in Section~2 of version~3~\cite{Vthree}. Then for
\(q\ne3\) the pairing has rank at most one at the order \((H,0)\) and at most two at
\((H+2,2)\). The state
\((L_{-1}^2-tL_{-2})\ve\) has zero norm, and the bound on the
rank shows that it pairs to zero with every connectivity measurement. This gives the
level-two equations, and a continuity argument extends them to \(q=3\). The
proof is in Sections~3 and~6 of version~3. It is not needed
here.
\end{remark}

\section{The plane setting}\label{setup}

We recall the statements of~\cite{Geo} that we use. All of them hold for every
\(1<q<4\).

\paragraph{Densities.}
For a partition \(\Pi\) of \(m\) points without singletons let
\(P_\Pi(z_1,\dots,z_m)\) be the density of the event that the partition of
the points into clusters is exactly \(\Pi\). It is the limit of
\(a_N^{-m}\phi[G_N(\Pi)]\), where \(\phi\) is the critical measure on \(\Z^2\),
\(G_N(\Pi)\) is the event for lattice points near \(Nz_j\), and \(a_N\) is a
constant times the probability \(\pi_1(N)\) that \(0\) is connected to distance
\(N\). The limit is locally uniform on separated points, continuous and
positive. For two points it is \(|z_1-z_2|^{-2d}\), and under a M\"obius map
\(f\) it is multiplied by \(\prod_j|f'(z_j)|^{-d}\)
\cite[Proposition~2.1]{Geo}.

\paragraph{Expansions.}
Consider a list \(X\) of distinct points in the open unit disc and a list
\(Y\) of points in the same disc, used in the reciprocal
coordinate \(1/z\). Blocks which meet both lists are called shared. They have
common names \(1,\dots,s\). All other blocks are private and have at least
two points. Put \(\zeta=e^{-T+\ii\theta}\) and let
\[
 F_{X,Y}(T,\theta)=|\zeta|^{md}\prod_{y\in Y}|y|^{-2d}
       P\bigl(\zeta X,\{1/y:y\in Y\}\bigr),
\]
where \(m\) is the number of points of \(X\) and \(P\) is the density of the
resulting exact partition. For every \(L\) there are \(\eta>0\) and a finite
sum with
\begin{equation}\label{expansion}
 F_{X,Y}(T,\theta)=\sum_{\rho\le L}\sum_{\ell,j}
   C_{(\rho,\ell),j}(X,Y)\,e^{-\rho T+\ii\ell\theta}T^j+O(e^{-(L+\eta)T}),
\end{equation}
uniformly in \(\theta\) and locally uniformly in \(X\) and \(Y\), with
continuous coefficients. The only term of order zero is the product of the two
marginals for \(s=0\). On a finite tree of nested discs with positive
clearances such expansions hold at all cuts simultaneously, and coefficients at
different cuts can be extracted in any order
\cite[Theorem~3.1 and Proposition~3.4]{Geo}. The orders are real. If \(s\) blocks
are shared, then every \((\rho,\ell)\) which occurs has the form
\begin{equation}\label{orders}
 \rho=\lambda+n,\qquad |\ell-l|\le n,\qquad \ell-l\equiv n\pmod2,\qquad
 n\in\Z_{\ge0},
\end{equation}
where \((\lambda,l)\) is one of the pairs \((A_k+tl^2/(2k^2),l)\) with
\(k\ge\max(2,s)\), \(l\in\Z\), or \((d+\frac t2j(j+1),0)\) with \(j\ge0\) and
\(s\le1\), or \((\frac t2j(j+2-2/t),0)\) with \(j\in\Z\) and \(s=0\)
\cite[Proposition~7.1]{Geo}. This is stated there for two nonempty lists, and we
use it only in this case.

\paragraph{States.}
Fix \(s\) and \(\lambda=(\rho,\ell)\). Two finite linear combinations of lists
\(X\) with \(s\) named shared blocks define the same \emph{state} if their
coefficients \(C_{\lambda,0}(\cdot,Y)\) agree for all \(Y\). The states form a
finite-dimensional space \(V_{s,\lambda}\), the class of \(X\) is written
\([X]_\lambda\), and \(C_{\lambda,0}\) induces a nondegenerate symmetric
bilinear form \(B\) on it. There are two commuting Virasoro actions \(L_n\),
\(\bL_n\) on the sum of these spaces. They preserve \(s\), the map \(L_n\)
sends \(V_{s,(\rho,\ell)}\) to \(V_{s,(\rho-n,\ell-n)}\), the map \(\bL_n\)
sends it to \(V_{s,(\rho-n,\ell+n)}\), and \(L_0-\bL_0=\ell\) and
\(N=\rho-L_0-\bL_0\) is nilpotent on \(V_{s,(\rho,\ell)}\). Moreover
\begin{equation}\label{logs}
 C_{\lambda,j}(X,Y)=\frac1{j!}B(N^j[X]_\lambda,[Y]_\lambda),
\end{equation}
and the whole space of order zero is spanned by the class \(\Omega\) of the empty
list, with \(B(\Omega,\Omega)=1\)
\cite[Propositions~11.3 and~11.6, Lemma~11.4]{Geo}. The space \(V\) there also
contains insertions of the stress tensor. By
\cite[Proposition~11.6]{Geo} lists of points suffice to define it.

\paragraph{Correlations of states.}
For states \(v_1,\dots,v_k\) at distinct points \(p_1,\dots,p_k\) of the
sphere, with their shared blocks identified in a given way, let \(\cA\) be
the correlation obtained by placing each state in a small disc and extracting
its coefficient. It is single valued and real analytic in the points
\cite[Theorem~13.1]{Geo}. With the coordinates \(z-p_i\) at finite points
and \(1/z\) at infinity, \(\partial_{p_i}\cA\) is the correlation with
\(L_{-1}v_i\) in place of \(v_i\), and
\begin{equation}\label{ward}
 \sum_i\sum_nf_{i,n}\,\cA(\dots,L_nv_i,\dots)=0
\end{equation}
for every rational vector field \(f\) which is regular outside the points
\(p_i\), with local components \(\sum_nf_{i,n}\xi^{n+1}\). At infinity the
component is \(-\xi^2f(1/\xi)\). The same holds for \(\bL_n\) and
\(\partial_{\bar p_i}\) \cite[(11.7) and Section~13]{Geo}. If some of the
points are in a small disc, \(\cA\) has an expansion as in \eqref{expansion} in the
radius of this disc, whose coefficients are obtained by extracting the coefficient at
this cut first \cite[Lemma~11.5]{Geo}.

\paragraph{The thermal field.}
Let \(E\) be the state of order \((H,0)\) of a private pair \(\pm\frac12\).
Its two- and three-point functions are
\begin{equation}\label{thermalnorm}
 \ip{E(x)E(y)}=K|x-y|^{-2H},\qquad
 \ip{E(x)\sigma(z)\sigma(z')}=K\frac{|z-z'|^{H-2d}}{|x-z|^H|x-z'|^H},
\end{equation}
with a number \(K=K(q)>0\) \cite[Proposition~9.1]{Geo}. In the proofs
\(K\) denotes this number, and Section~\ref{normalized} shows that it is the limit
in Theorem~\ref{main}. Here \(\sigma\) is a
single point, and the two points \(z,z'\) are in one block. The state
\(\ve=E/\sqrt K\) satisfies
\(B(\ve,\ve)=1\), \(N\ve=0\), \(L_n\ve=\bL_n\ve=0\) for \(n\ge1\) and
\begin{equation}\label{null}
 (L_{-1}^2-tL_{-2})\ve=0,\qquad (\bL_{-1}^{\,2}-t\bL_{-2})\ve=0,
\end{equation}
so \(L_0\ve=\bL_0\ve=h\ve\) \cite[Corollary~10.4]{Geo}. In the correlations with
points these are the level-two equations \cite[Proposition~10.1]{Geo}.

\paragraph{The equation for four fields.}
Let \(a\) be a state with \(L_na=\bL_na=0\) for \(n\ge1\) and
\(L_0a=\bL_0a=ga\), and let \(a'\) be another one with the same \(g\). Put
\[
 G(x)=\cA\bigl(a(0),\ve(x),\ve(1),a'(\infty)\bigr),
\]
where the shared blocks of \(a\) and \(a'\) are identified by their
names. Use \eqref{ward} with the fields \(1\), \(z\) and \(1/(z-x)\). At infinity
their components start at \(\xi^2\), \(\xi\) and \(\xi^3\). So the first and the
third give nothing there, and the second gives \(-g\). Write
\(\partial_0\) and \(\partial_1\) for the insertion of \(L_{-1}\) at \(0\) and
\(1\). The first two fields give
\(\partial_1G=-x\partial_xG-2hG\) and
\(\partial_0G=(x-1)\partial_xG+2hG\). By the third one the insertion of \(L_{-2}\)
at \(x\) gives
\[
 \Bigl[\frac{\partial_0}x+\frac g{x^2}
   -\frac{\partial_1}{1-x}+\frac h{(1-x)^2}\Bigr]G .
\]
With \eqref{null} we obtain
\begin{equation}\label{ode}
 G''+t\Bigl(\frac1x+\frac1{x-1}\Bigr)G'
 -t\Bigl[\frac g{x^2}+\frac h{(x-1)^2}-\frac{2h}{x(x-1)}\Bigr]G=0,
\end{equation}
where the primes are derivatives in \(x\), and the same equation in
\(\bar x\). At \(0\) the exponents are the roots \(p\) of
\(p(p-1)+tp-tg=0\). At \(1\) they are \(-2h\) and \(-2h+2t-1\).

Apply the inverse of the fundamental matrix of \eqref{ode} and of its
conjugate. This shows that on a simply connected part of
\(\C\setminus\{0,1\}\) the function \(G\) is a combination, with constant
coefficients, of products of a solution in \(x\) and a solution in \(\bar x\).

The two thermal states near \(1\) form a disc without shared blocks. The term of
lowest order there is the vacuum, and it gives
\begin{equation}\label{vacuum}
 \lim_{x\to1}|1-x|^{2H}G(x)=B(\ve,\ve)B(a,a')=B(a,a') .
\end{equation}

\section{The coefficient of two connections}\label{normalized}

We prove part (i) of Theorem~\ref{main}.

\paragraph{The limit.}
Put \(z_1=x+u/2\), \(z_2=x-u/2\) and fix distinct points \(x,z_3,z_4\).
Then
\begin{equation}\label{C}
 |z_3-z_4|^{-2d}\,C(w)=|u|^{2d}\bigl(P_{1234}+P_{12|34}\bigr)-P_{34}.
\end{equation}
By \eqref{expansion}, applied to \(P_{1234}\) with \(s=1\) and to
\(P_{12|34}\) with \(s=0\), the right side has a finite expansion in
\(u=|u|e^{\ii\theta}\), up to an error which is smaller than \(|u|^H\) by a
power. By \cite[(9.8), in the proof of Proposition~9.1]{Geo} it is nonnegative and \(O(|u|^H)\), uniformly in
\(\theta\). So all its coefficients of order less than \(H\) vanish, and so do
the coefficients of order \(H\) with a positive power of the logarithm. By
\eqref{orders} an order \(H\) needs \(n\le1\), since all starting orders
\(\lambda\) are nonnegative, \(H<5/4\) and \(A_2-H=2+\frac3{2t}-2t>0\). For \(n=1\) its spin is \(\pm1\). This is excluded by the symmetry
\(u\mapsto-u\). Only the spin zero is left. For \(s=1\) the scalar orders with
\(n=0\) are \(d<H\) and \(d+\frac t2j(j+1)\ge d+t>H\). So \(P_{1234}\) does
not contribute, and the coefficient for \(P_{12|34}\) is
\(\ip{E(x)\sigma(z_3)\sigma(z_4)}\). By \eqref{thermalnorm} the right side of
\eqref{C} is
\[
 K|u|^H\frac{|z_3-z_4|^{H-2d}}{|x-z_3|^H|x-z_4|^H}+o(|u|^H).
\]
Since \(|w|=|u||z_3-z_4||x-z_3|^{-1}|x-z_4|^{-1}(1+O(|u|))\), and \(C\) depends only on
\(w\), this gives \(C(w)=K|w|^H(1+o(1))\) with the number \(K>0\) of
\eqref{thermalnorm}.

\paragraph{The connection calculation.}
The state \(\sigma\) of a single point has the lowest order \(d\) for \(s=1\). It
is annihilated by \(L_n\) and \(\bL_n\) for \(n\ge1\), it has \(g=d/2\) and
\(B(\sigma,\sigma)=1\), and it spans \(V_{1,(d,0)}\)
\cite[Lemma~17.1]{Geo}. Let \(F\) be the function \(G\) for \(a=a'=\sigma\). For
\(x\to0\) the lowest order is \(d\), and by \eqref{thermalnorm} the component
of \(\ve(1)\sigma(0)\) in \(V_{1,(d,0)}\) is \(\sqrt K\,\sigma\). The same holds on
the other side of the cut, for \(\ve(1)\) and \(\sigma(\infty)\). Hence
\begin{equation}\label{atzero}
 F(x)=K|x|^{-H}(1+o(1))\qquad(x\to0).
\end{equation}
For \(g=d/2\) the exponents at \(0\) are \(-h\) and \(t/2-h\).
Factoring out \(D(x)=x^{-h}(1-x)^{-2h}\) gives
\[
 x(1-x)y''+[c_0-(1+a+b)x]y'-ab y=0,
 \quad a=1-3t/2,\quad b=1-t,\quad c_0=1-t/2 .
\]
Set \(\Delta=c_0-a-b=2t-1\). Use the solutions
\[
 f_1=D\,{}_2F_1(a,b;c_0;x),\qquad
 f_2=D x^{1-c_0}{}_2F_1(1+a-c_0,1+b-c_0;2-c_0;x),
\]
which are real on \(0<x<1\). The difference \(t/2\) of the exponents at zero is not an
integer, and \(F\) is single valued. So
\(F=K|f_1|^2+J|f_2|^2\) with a constant \(J\). Gauss continuation to
solutions with leading coefficient one at \(1\) gives the two rows of the
connection matrix
\begin{equation}\label{matrix}
\begin{aligned}
 u&=\frac{\Gamma(c_0)\Gamma(\Delta)}
             {\Gamma(c_0-a)\Gamma(c_0-b)},&
 v&=\frac{\Gamma(c_0)\Gamma(-\Delta)}
             {\Gamma(a)\Gamma(b)},\\
 u_2&=\frac{\Gamma(2-c_0)\Gamma(\Delta)}
             {\Gamma(1-a)\Gamma(1-b)},&
 v_2&=\frac{\Gamma(2-c_0)\Gamma(-\Delta)}
             {\Gamma(1+a-c_0)\Gamma(1+b-c_0)} .
\end{aligned}
\end{equation}
Use the entire reciprocal gamma function for denominators.
Since \(1<\Delta<2\), the mixed term at one must vanish. With
\eqref{vacuum} this gives
\(Ku^2+Ju_2^2=1\) and \(Kuv+Ju_2v_2=0\). The determinant
\(uv_2-u_2v\) is \(-t/(2\Delta)\) by the Wronskian, and \(u_2\ne0\). Solving for
\(K\) gives
\(K=v_2/(u(uv_2-u_2v))\). At \(t=4/3\), \(v=0\) and \(u=2\), so
\(K=1/4\). With the value of the determinant the formula is that
of~\cite[Proposition~18.1]{Geo}. This proves part (i).

\section{The lowest order for \texorpdfstring{\(r\)}{r} shared clusters}\label{sec:ground}

Let \(r\ge2\). By \eqref{orders} no order below \(A_r\) occurs for \(s=r\), the
only pair with \(\rho=A_r\) is \((A_r,0)\), and the next order is larger by a
positive amount. We show that \((A_r,0)\) does occur, and without logarithms. Let
\(\Lambda_n=[-n,n]^2\). Constants
\(c,C>0\) depend only on \(q\), \(r\) and the lists in question. The notation
\(f\asymp g\) means that \(f/g\) is between two such constants.

\begin{proposition}\label{ground}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item For all lists \(X,Y\) with \(r\) shared blocks there is \(C\) with
\(F_{X,Y}(T,\theta)\le Ce^{-A_rT}\) for all \(T\ge4\) and \(\theta\).
\item Let \(X_0\) consist of the points \(\frac12e^{2\pi\ii k/r}\), and
\(Y_0\) of the points \(\frac12e^{-2\pi\ii k/r}\), where in both lists the
\(k\)-th point is in the \(k\)-th shared block, \(1\le k\le r\). There is
\(c>0\) with \(F_{X_0,Y_0}(T,0)\ge ce^{-A_rT}\) for all \(T\ge4\).
\end{enumerate}
\end{proposition}

We use the following facts about the critical measure \(\phi\) on \(\Z^2\).
\begin{enumerate}[label=(I\arabic*),leftmargin=2.6em]
\item\label{I:rsw} A tube at scale \(n\) is a chain of a bounded number of
overlapping squares with sides of order \(n\). With probability at least \(c>0\) it
contains an open path from its first square to its last one, for all boundary
conditions on the tube. The same holds for open circuits in
\(\Lambda_{2n}\setminus\Lambda_n\), and for dual-open paths and circuits
\cite{DST}, see \cite[Proposition~6]{GMM}. The measure has the domain
Markov property, positive association and monotonicity in the boundary conditions.
\item\label{I:mix} An event which depends only on the edges in \(\Lambda_{n/2}\)
has, up to constants, the same probability under \(\phi\) and for all boundary
conditions on \(\Lambda_n\) \cite[(2.4)]{DMT}.
\item\label{I:arms} Let \(\pi_{2r}(m,n)\) be the probability that
\(\Lambda_n\setminus\Lambda_m\) is crossed by \(2r\) disjoint arms, alternately
open and dual-open. For \(0<\rho\le\frac14\)
\[
 c\rho^{A_r}\le\liminf_{n\to\infty}\pi_{2r}(\rho n,n)\le
 \limsup_{n\to\infty}\pi_{2r}(\rho n,n)\le C\rho^{A_r}
\]
\cite[Theorem~1]{Arms}. The exponent there is
\((16r^2-(4-\kappa)^2)/(8\kappa)\) with \(\kappa=4t\), which is \(A_r\).
\item\label{I:sep} Let \(n\ge4m\). Explore all interfaces of
\(\Lambda_{2m}\setminus\Lambda_m\) that start on \(\partial\Lambda_{2m}\).
The component of the unexplored region which contains \(\Lambda_m\) is called
\(D_{\rm in}\). If an interface reaches \(\partial\Lambda_m\), the boundary of \(D_{\rm in}\) consists of
alternating open and dual-open paths, called petals, whose ends
are on \(\partial\Lambda_m\). In the same way \(D_{\rm out}\) contains the outside of
\(\Lambda_n\) and is found from the interfaces of
\(\Lambda_n\setminus\Lambda_{n/2}\) that start on \(\partial\Lambda_{n/2}\).
Let \(\mathcal S\) be the event that there are \(2r\) alternating arms outside
of \(D_{\rm in}\cup D_{\rm out}\) which join \(2r\) different petals of \(D_{\rm in}\) to \(2r\) different petals of
\(D_{\rm out}\), each of its own colour, and that the ends of the petals have distances
at least \(\eta m\) on \(\partial\Lambda_m\) and at least \(\eta n\) on
\(\partial\Lambda_n\). For some \(\eta>0\),
\(\phi(\mathcal S)\ge c\,\pi_{2r}(m,n)\) \cite[Definition~7 and Theorem~8]{GMM}.
The arms of that definition cross \(\Lambda_n\setminus\Lambda_m\). Such an arm
contains a piece from its last point on \(\partial D_{\rm in}\) to its next point on
\(\partial D_{\rm out}\). These pieces are disjoint, have the cyclic order of the
arms and end on petals of their own colour. Since the colours alternate, the
petals are different. Indeed, if two pieces of one colour ended on the same petal,
a piece of the other colour would have to end there too. The papers \cite{Arms}
and~\cite{GMM} count arms with slightly different conventions at the two boundaries. This
shifts the radii by a bounded amount and does not affect the limit in \ref{I:arms}.
\end{enumerate}
We also need the one-arm probabilities at two scales. By \ref{I:rsw}, positive
association and \ref{I:mix}, \(\phi(0\leftrightarrow(n,0))\asymp\pi_1(n)^2\).
The density of a pair is \(|z_1-z_2|^{-2d}\), so for \(0<\rho\le1\)
\begin{equation}\label{onearm}
 c\rho^{-d}\le\liminf_{n\to\infty}\frac{\pi_1(\rho n)}{\pi_1(n)}\le
 \limsup_{n\to\infty}\frac{\pi_1(\rho n)}{\pi_1(n)}\le C\rho^{-d},
\end{equation}
where the constants do not depend on \(\rho\). For \(\rho\in[\epsilon,1]\) the
quotient is between two constants which depend on \(\epsilon\).

\begin{proof}[Proof of (a)]
Let \(m=e^{-T}N\), and place the points of \(\zeta X\) and \(1/Y\) on the lattice at scale
\(N\). Let \(\epsilon>0\) be small, depending on the
distances in the two lists. Boxes of radius \(2\epsilon m\) around the inner
points and of radius \(2\epsilon N\) around the outer points are disjoint. The
former are in \(\Lambda_m\), and the latter are outside of
\(\Lambda_{N/\sqrt2}\), since the outer points have modulus larger than \(1\).

Suppose that the partition is the given one. No block is a singleton, so each
point is connected to the boundary of the box of half the radius around it.
For each shared block \(k\) there is an open path in its cluster which crosses
\(\Lambda_{N/\sqrt2}\setminus\Lambda_m\). These \(r\) crossings belong to
different clusters. So between two consecutive ones there is a dual-open
crossing, and there are \(2r\) alternating arms. Reveal the edges outside of
one box after the other and use \ref{I:mix}. If \(X\) has \(M\) points and
\(Y\) has \(M'\) points, the probability of the partition is at most
\[
 C\,\pi_1(\epsilon m)^M\,\pi_1(\epsilon N)^{M'}\,\pi_{2r}(m,N/\sqrt2).
\]
Divide by \(a_N^{M+M'}\asymp\pi_1(N)^{M+M'}\), let \(N\to\infty\) and
use \eqref{onearm} and \ref{I:arms}. The density is at most
\(Ce^{MdT}e^{-A_rT}\). The prefactor \(|\zeta|^{Md}=e^{-MdT}\) in \(F_{X,Y}\)
cancels the first factor.
\end{proof}

\begin{proof}[Proof of (b)]
Let \(m=e^{-T}N\) and \(n=N\). Reveal \(D_{\rm in}\), \(D_{\rm out}\) and the state of all
edges outside of them. This decides whether \(\mathcal S\) occurs. Suppose that it does,
and choose arms as in \ref{I:sep}. Number them such that the open arms
\(\alpha_1,\dots,\alpha_r\) and the dual-open arms
\(\beta_1,\dots,\beta_r\) come in the order
\(\alpha_1,\beta_1,\alpha_2,\dots,\beta_r\) counterclockwise. No edge in
\(\Lambda_m\) or outside of \(\Lambda_n\) has been revealed, and given what has been
revealed the edges in \(D_{\rm in}\cup D_{\rm out}\) have a random-cluster law with
some boundary condition.

\emph{Tubes that reach a petal.}
Let \(Q\) be the petal of \(D_{\rm in}\) at which one of the arms ends, and suppose that \(Q\) is open. Its two ends
cut out an arc \(I\) of \(\partial\Lambda_m\) such that \(Q\) and \(I\) enclose
a region in \(\Lambda_{2m}\setminus\Lambda_m\), and \(I\) has length at least
\(\eta m\). Let \(S\) be a tube whose width is a small multiple of \(\eta m\) and which starts in
\(\Lambda_m\), crosses \(\partial\Lambda_m\) once, in \(I\) and away from its ends and from
the corners, and ends outside of \(\Lambda_{2m}\). A path in \(S\) from its start to
its end leaves \(\Lambda_m\) through \(I\), so it has to leave \(D_{\rm in}\), and
the first point of \(\partial D_{\rm in}\) which it meets is on \(Q\). Let \(S'\)
be the component of \(S\cap D_{\rm in}\) which contains the start of \(S\). The
rest of \(S\) meets \(S'\) only in points of \(Q\). For every configuration outside of
\(S'\) the law in \(S'\) dominates the restriction to \(S'\) of
the law in \(S\) with free boundary condition. Indeed, conditionally on all
edges in \(S\setminus S'\), the latter law is a random-cluster law in \(S'\) whose boundary
condition joins at most points of \(Q\) with each other, and in the former law
these points are joined, because \(Q\) is open. So by \ref{I:rsw} there is an open path from the start of
\(S\) to \(Q\) in \(S'\) with a probability of at least \(c\), for every configuration
outside of \(S'\). The same holds for dual-open petals and dual-open paths, and for the petals
of \(D_{\rm out}\).

\emph{The construction in \(\Lambda_m\).}
Let \(x_k=\frac12me^{2\pi\ii k/r}\), rounded to the lattice, and let
\(\epsilon>0\) be small. Choose disjoint tubes as above, one for each arm. The tube of
\(\alpha_k\) starts in the box \(\Lambda_{\epsilon m}(x_k)\) of radius \(\epsilon m\) around \(x_k\)
and stays outside of \(\{|z|<\frac14m\}\). The tube of
\(\beta_k\) starts in \(\{|z|<\frac18m\}\) and stays outside of the boxes
\(\Lambda_{4\epsilon m}(x_j)\). Such tubes exist, because the \(2r\) arcs \(I\) have the cyclic order
of the arms. Two families of \(2r\) points on the two boundaries of
\(\{\frac34m<|z|<m\}\) can be joined in a given cyclic order by disjoint curves
which make at most one turn. Since the arcs have length at least
\(\eta m\), we can take the tubes from a finite family which depends only on
\(r\) and \(\eta\), after scaling by \(m\). Consider the following events.
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
\item There is a dual-open circuit in \(\{\frac18m<|z|<\frac14m\}\), and the
tube of each \(\beta_k\) contains a dual-open path from its first square to the
petal of \(\beta_k\). These paths cross the circuit.
\item For each \(k\) there is an open circuit in
\(\Lambda_{4\epsilon m}(x_k)\setminus\Lambda_{2\epsilon m}(x_k)\), the point \(x_k\) is
connected to \(\partial\Lambda_{4\epsilon m}(x_k)\) in this box, and the tube of
\(\alpha_k\) contains an open path from its first square to the petal of
\(\alpha_k\). So \(x_k\) is connected to this petal.
\end{enumerate}
The edges used in (1) and in (2) are in two disjoint sets of tubes, annuli and
boxes, where of each tube we take the part \(S'\). Given
everything outside of the first set, the event (1) has a probability of at least
\(c\), by positive association for the dual. Given everything outside of the second
set, the event (2) has a probability of at least
\(c\,\pi_1(m)^r\), by positive association and since the connection of \(x_k\) has a
probability of at least \(c\,\pi_1(m)\) by \ref{I:mix} and \ref{I:rsw}. So (1) and (2) occur together with a
probability of at least \(c\,\pi_1(m)^r\).

\emph{The construction outside of \(\Lambda_n\).}
Do the same outside of \(\Lambda_n\) with the points
\(y_k=2ne^{2\pi\ii k/r}\) and a dual-open circuit in \(\{4n<|z|<8n\}\), and
with the petals of \(D_{\rm out}\), where the tubes of the \(\beta_k\) start in
\(\{|z|>8n\}\).
This has a conditional probability of at least \(c\,\pi_1(n)^r\), given
everything that has been revealed and the edges in \(D_{\rm in}\).

\emph{The partition.}
If all this occurs, then \(x_k\) and \(y_k\) are connected through
two petals and the arm \(\alpha_k\). The dual-open arms \(\beta_1,\dots,\beta_r\)
are connected to the inner and the outer circuit. So the region between the
two circuits is divided into \(r\) parts by dual-open paths, and the part between \(\beta_{k-1}\) and
\(\beta_k\) contains \(x_k\) and \(y_k\) and no other one of these points. The clusters of
\(x_1,\dots,x_r\) are therefore different, since \(r\ge2\). The points \(x_k\) and \(y_k\) are the points of
\(\zeta X_0\) and \(1/Y_0\) at scale \(N\) for \(\theta=0\). So the partition is the
required one with a probability of at least
\[
 c\,\pi_1(m)^r\pi_1(n)^r\,\pi_{2r}(m,n).
\]
Divide by \(a_N^{2r}\), let \(N\to\infty\) and use \eqref{onearm} and
\ref{I:arms}. As in (a), this gives (b).
\end{proof}

\begin{corollary}\label{state}
The classes \(\Phi=[X_0]_{(A_r,0)}\) and \(\Phi'=[Y_0]_{(A_r,0)}\) satisfy
\(B(\Phi,\Phi')>0\). They are annihilated by \(N\) and by \(L_n\) and
\(\bL_n\) for \(n\ge1\), and \(L_0\) and \(\bL_0\) act on them as
\(g=A_r/2\).
\end{corollary}

\begin{proof}
For \(s=r\) the expansion \eqref{expansion} begins with
\(e^{-A_rT}\sum_jC_jT^j\), where \(C_j=C_{(A_r,0),j}(X,Y)\) does not depend
on \(\theta\), and the error is smaller by a power of \(e^{-T}\). By
Proposition~\ref{ground}(a) \(C_j=0\) for all \(j\ge1\) and all \(X,Y\).
So \(N=0\) on \(V_{r,(A_r,0)}\) by \eqref{logs} and since \(B\) is
nondegenerate. By Proposition~\ref{ground}(b) \(B(\Phi,\Phi')=C_0(X_0,Y_0)>0\). For
\(n\ge1\) the operators \(L_n\) and \(\bL_n\) map to spaces of order
\(A_r-n<A_r\), which are zero. On \(V_{r,(A_r,0)}\) we have \(L_0-\bL_0=0\)
and \(L_0+\bL_0=A_r-N=A_r\).
\end{proof}

\section{A logarithm for every number of clusters}\label{sec:log}

We prove part (ii) of Theorem~\ref{main}. Let \(G\) be the function of
Section~\ref{setup} for \(a=\Phi\) and \(a'=\Phi'\), so \(g=A_r/2\). It
satisfies \eqref{ode} and its conjugate, it is single valued, and it does not vanish
identically, because of \eqref{vacuum} and
Corollary~\ref{state}.

\paragraph{The solutions at zero.}
Since \(tA_r/2=\frac14(r^2-(t-1)^2)\), the exponents at zero are \(p\) and
\(p+r\) with \(p=(1-t-r)/2\). Removing \(x^p(1-x)^{-2h}\) from \eqref{ode} gives the Gauss
equation with parameters \(a=1-t-r\), \(b=1-t\) and \(c_0=1-r\). Let \(g_+\)
be the solution
\[
 g_+=x^{p+r}(1-x)^{-2h}{}_2F_1(1-t,1-t+r;1+r;x).
\]
In the recursion for a power series that begins with \(x^p\), the
coefficient of index \(k+1\) is multiplied by \((k+1)(c_0+k)\) and the one of
index \(k\) by \((a+k)(b+k)\). For \(k=r-1\) the first factor is zero, and
before that it is not. The numbers \(a+k\) and \(b+k\) are not zero, because
\(t\) is not an integer. So there is no such series, and the second solution has
the form
\[
 g_-=x^p(1-x)^{-2h}\bigl(1+O(x)\bigr)+\ell\,(\log x)\,g_+,
 \qquad \ell\ne0,
\]
where \(O(x)\) stands for a convergent power series and \(\ell\) is real.

\paragraph{Single-valuedness at zero.}
Write \(G\) as a combination of \(g_-\overline{g_-}\), \(g_-\overline{g_+}\),
\(g_+\overline{g_-}\) and \(g_+\overline{g_+}\) with coefficients
\(b_{--}\), \(b_{-+}\), \(b_{+-}\) and \(b_1\). When \(x\) goes around zero, both
solutions are multiplied by \(e^{2\pi\ii p}\), and in addition \(g_-\) becomes
\(g_-+2\pi\ii\ell g_+\). The common phase cancels in \(G\). The change of
\(G\) is
\[
 b_{--}\bigl(2\pi\ii\ell(g_+\overline{g_-}-g_-\overline{g_+})
     +4\pi^2\ell^2|g_+|^2\bigr)
 +2\pi\ii\ell(b_{-+}-b_{+-})|g_+|^2 .
\]
It has to vanish, so \(b_{--}=0\) and \(b_{-+}=b_{+-}=:b_0\), and
\begin{equation}\label{bilinear}
 G=b_0(g_-\overline{g_+}+g_+\overline{g_-})+b_1|g_+|^2 .
\end{equation}

\paragraph{The coefficient \(b_0\) is not zero.}
Suppose that \(b_0=0\). Then \(b_1\ne0\) and \(G=b_1|g_+|^2\). Near \(1\) the
solution \(g_+\) is a combination of the solutions with the exponents
\(-2h\) and \(-2h+2t-1\) and leading coefficient one, with coefficients
\[
 \frac{\Gamma(1+r)\Gamma(2t-1)}{\Gamma(r+t)\Gamma(t)}
 \qquad\text{and}\qquad
 \frac{\Gamma(1+r)\Gamma(1-2t)}{\Gamma(1-t)\Gamma(1-t+r)} .
\]
For \(1<t<\frac32\) none of the arguments is an integer \(\le0\), so both are finite and not
zero. Hence \(|g_+|^2\) contains products of the two different solutions. Under a
turn around \(1\) they are multiplied by \(e^{\pm2\pi\ii(2t-1)}\ne1\), since
\(1<2t-1<2\). This contradicts the fact that \(G\) is single valued. So \(b_0\ne0\).

\paragraph{The expansion at zero.}
Let \(x=|x|e^{\ii\theta}\). The terms with \(b_0\) in \eqref{bilinear} give
\begin{equation}\label{leading}
 b_0|x|^{2p+r}\bigl(e^{\ii r\theta}+e^{-\ii r\theta}\bigr)
\end{equation}
and further powers. The logarithms in \(G\) add up to
\(b_0\ell\,|g_+|^2\log|x|^2\). Their lowest term is
\(b_0\ell|x|^{2(p+r)}\log|x|^2\). It has spin zero, and no other logarithm
occurs at the order \(2(p+r)\).

\paragraph{Back to points.}
Consider the function
\[
 G_2(x)=\cA\bigl(\Phi(0),\ve(x),\ve(2),\Phi'(\infty)\bigr).
\]
By dilation it is a nonzero constant times \(G(x/2)\). Put
\(x=\frac12\zeta\) with \(\zeta=e^{-T+\ii\theta}\). The points \(0\) and
\(x\) are the images of \(0\) and \(\frac12\) under multiplication by \(\zeta\). The
states \(\Phi\) and \(\ve\) in the coordinates of the unit disc before this
multiplication give the additional factor \(|\zeta|^{A_r+H}\). So
\begin{equation}\label{cut}
 |\zeta|^{A_r+H}G_2(\tfrac12\zeta)
\end{equation}
has an expansion of the form \eqref{expansion}, and its coefficients are obtained from
those of \(F_{X,Y}\), with the lists \(X\) and \(Y\) as follows. The list
\(X\) consists of a small copy of
\(X_0\) at \(0\) and a small private pair with centre \(\frac12\). The list
\(Y\) consists, in the coordinate \(1/z\), of a small copy of \(Y_0\) at
\(0\) and a small image of a private pair with centre \(2\). So \(X\) and
\(Y\) have \(r+2\) points each, and the partition is that of part (ii). The
coefficients of \eqref{cut} result from \(C_{\lambda,j}(X,Y)\) by extracting
the coefficients in the four small radii that define the states \(\Phi\), \(\ve\), \(\ve\),
\(\Phi'\), and by division by the constant \(K\).

By \(H=\frac{3t}2-1\) and \(2p+r=1-t\),
\[
 A_r+H+2p+r=A_r+\tfrac t2,\qquad A_r+H+2(p+r)=A_r+\tfrac t2+r .
\]
So by \eqref{leading} the coefficients of \eqref{cut} at the order \(A_r+t/2\) and
spins \(\pm r\) without \(T\) are not zero. Since \(\log|x|^2=-2T-2\log2\), the coefficient of
\(T\exp[-(A_r+t/2+r)T]\) at spin zero is a nonzero multiple of \(b_0\ell\). If
one of the functions
\[
 C_{(A_r+t/2,\,r),0},\qquad C_{(A_r+t/2,\,-r),0},\qquad C_{(A_r+t/2+r,\,0),1}
\]
of \((X,Y)\) vanished for all lists \(X\), \(Y\) with \(r+2\) points and the given
partition, then the coefficient of \eqref{cut} obtained from it would vanish too. So
none of the three functions is identically zero. They are continuous on the
configurations of separated points. Call them \(C_1,C_2,C_3\). For each \(i\) the smooth
compactly supported tests \(f\) of \(X\) with \(\int C_i(X,Y)f(X)\,dX=0\) for all
\(Y\) form a proper subspace of all tests of \(X\). Three proper subspaces do not
cover the space, so there is an \(f\) outside of all three. Then the three functions
\(\int C_i(X,Y)f(X)\,dX\) of \(Y\) are continuous and not identically zero. In the
same way there is a test \(g\) of \(Y\) whose integral against each of them is not
zero. For the test \(f(X)g(Y)\) all three coefficients are nonzero. This proves part (ii) and completes the proof of
Theorem~\ref{main}. \qed

\medskip
The argument detects these coefficients in exact connection probabilities.
It does not identify a microscopic bond energy or the complete logarithmic
module to which the states belong.

\section*{AI assistance}
AI tools assisted with developing and checking the mathematical
arguments and with drafting and editing this manuscript. The checks
by AI agents were informal.

\end{document}